\documentclass[11pt,letterpaper]{article}
\usepackage[margin=1.15in,top=1.18in,bottom=1.12in,headheight=15pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,xcolor,fancyhdr}
\usepackage{hyperref}
\definecolor{ink}{rgb}{0.065,0.175,0.255}
\definecolor{accent}{rgb}{0.53,0.13,0.17}
\definecolor{muted}{rgb}{0.29,0.35,0.4}
\hypersetup{colorlinks=true,urlcolor=accent,linkcolor=accent,citecolor=accent,
pdftitle={Nonselection at equal discount and viscosity},pdfauthor={Akram Younso (project director and contact)}}
\newtheoremstyle{result}{10pt}{10pt}{\itshape}{}{\bfseries\color{accent}}{.}{.45em}{}
\theoremstyle{result}
\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{cor}[thm]{Corollary}

\theoremstyle{definition}

\newcommand{\R}{\mathbb R}

\newcommand{\T}{\mathbb T}

\newcommand{\dd}{\,\mathrm d}

\newcommand{\diam}{\operatorname{diam}}
\newcommand{\dist}{\operatorname{dist}}

\newcommand{\ee}{\mathrm e}
\newcommand{\smallhead}[1]{\par\medskip\noindent{\bfseries\color{ink}#1.}\enspace}

\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\numberwithin{equation}{section}
\newcommand{\one}{\mathbf{1}}

\newcommand{\cR}{\mathcal R}

\newcommand{\cE}{\mathcal E}

\newcommand{\K}{\mathcal K}

\begin{document}
\thispagestyle{empty}
\noindent{\color{accent}\sffamily\bfseries HAMILTON--JACOBI EQUATIONS}
\par\vspace{11pt}
{\raggedright\noindent\color{ink}\fontsize{25}{29}\selectfont\bfseries
Nonselection at equal discount\\
and viscosity\par}
\vspace{8pt}
\noindent{\large\textbf{Akram Younso}}\quad{\small Project director and contact person}\\[2pt]
{\small\href{mailto:AkramYounso@protonmail.com}{AkramYounso@protonmail.com}}
\par\medskip
\noindent{\color{accent}\rule{\linewidth}{0.7pt}}
\par\medskip
\noindent\textbf{Abstract.}
Consider the unique periodic solution of
\[
           h v_h+H(x,Dv_h)-h\Delta v_h=0,\qquad h\downarrow0 .
\]
We give a negative answer to the general convex convergence question
in Remark 4(iv) of Mitake, Ni and Tran \cite{MNT}. A fixed smooth,
superlinear and strictly convex kinetic energy in one space dimension
suffices. With two wells even the difference of the solution values at
two fixed points can fail to converge. A local comparison formula allows
one to prescribe any compact connected set of positive values at finitely
many wells. A second construction realizes arbitrary compact connected
families of smooth functions as limiting traces for a smooth convex
Hamiltonian in one extra dimension. Neither construction is uniformly
convex in momentum. The critical additive constant is zero throughout.

\bigskip
\noindent{\bfseries\color{ink}One explicit example}\par\medskip
\noindent On a circle use $H(x,p)=K(|p|)-V(x)$.
Set $K(s)=s^2\exp(-1/s^2)$ for $s>0$ and $K(0)=0$.
This is smooth, strictly convex and of quadratic growth.
Give $V$ a single zero at $0$, with
\[
  V(x)=K\!\left(|x|(2+\sin(\log(1/|x|)))\right)
           \qquad(0<|x|\ll1).
\]
Extend positively and smoothly elsewhere. Both functions are smooth even
at zero. For large $t$ set
\[
        h(t)=K\big(\ee^{-t}(2+\sin t)\big).
\]
The result at the center is
\begin{equation*}
 \boxed{\quad v_{h(t)}(0)=2+\sin t+o(1).\quad}
\end{equation*}
In particular the cluster set at this point is the entire interval $[1,3]$.
Sections~\ref{sec:local}--\ref{sec:example} give the proof and the
two-well version.

\newpage

\section{What changes at the critical scaling}\label{sec:intro}

Write $\T^d=\R^d/\mathbb Z^d$. We study
\begin{equation}\label{eq:main}
        h(v_h-\Delta v_h)+H(x,Dv_h)=0\quad\text{on }\T^d.
\end{equation}
The coefficient of the value itself is the discount. The coefficient of
$-\Delta$ is the viscosity. A positive discount fixes the additive constant,
so both the value at a point and differences of values are meaningful.

Mitake, Ni and Tran \cite{MNT} obtain selection in the mechanical
nondegenerate setting at this scaling. They ask whether convergence holds
in general for $C^2$ coercive convex Hamiltonians. Related results for
hyperbolic Aubry sets are given by Iturriaga and Sánchez Morgado
\cite{ISM}. The setting with faster vanishing viscosity has a different
selection principle \cite{NOD}. A counterexample at zero discount
\cite{LTY} does not give a counterexample to \eqref{eq:main}.

\begin{thm}[Strict convexity]\label{thm:critical}
There is a single smooth, even, strictly convex and superlinear function of
one momentum variable, of quadratic growth at infinity, with the following
property. For any distinct $x_1,\ldots,x_m$ on a circle and nonempty compact
connected $C\subset(0,\infty)^m$ one can choose a nonnegative smooth
potential $V$, vanishing exactly at these points, such that for
$H(x,p)=K(|p|)-V(x)$ the cluster set of
\[
           (v_h(x_1),\ldots,v_h(x_m))
\]
is exactly $C$. The full uniform cluster set is homeomorphic to $C$ by this
evaluation. In a variant $H_{pp}$ is strictly positive except at the $m$
phase points $(x_i,0)$.
\end{thm}

Throughout, strict convexity means strict inequality on nontrivial chords.
It does not require the Hessian to be positive definite at every point.
The last distinction is essential in the examples. Theorem~\ref{thm:critical}
makes no assertion about the general Tonelli problem.

\begin{thm}[Traces]\label{thm:trace}
Let $\K$ be any nonempty compact connected subset of
$C^\infty(\T^n)$ with its smooth topology. On $\T^{n+1}$ there is a fixed
smooth coercive convex Hamiltonian of quadratic growth for which the
uniform cluster set of $v_h$ is mapped homeomorphically onto $\K$ by
restriction to $\T^n\times\{0\}$. The momentum Hessian is positive
definite away from two spatial hypersurfaces.
\end{thm}

The two proofs use different features of degeneracy. In
Theorem~\ref{thm:critical} the active scale is where the kinetic energy
first reaches $h$. In Theorem~\ref{thm:trace} a normal drift averages a
tangential Hamiltonian at a scale that moves with $h$. The first theorem
requires only barriers for the original equation. The second uses a
nonlinear first-order equation for extending the trace.

\section{Basic estimates}\label{sec:compact}

Our Hamiltonians are smooth and obey, with fixed $c,C>0$,
\begin{equation}\label{eq:growth}
 c|p|^2-C\le H(x,p)\le C(1+|p|^2),\qquad
 |H_x(x,p)|\le C(1+|p|^2).
\end{equation}
For each $0<h\le1$ there is a unique smooth periodic solution, and
\begin{equation}\label{eq:basic}
                \|h v_h\|_\infty+\|Dv_h\|_\infty\le C'.
\end{equation}
Indeed the maximum principle at extrema bounds the first term.
At a maximum of $|Dv_h|^2$, put $p=Dv_h$. Differentiation gives
\[
 h|D^2v_h|^2+h|p|^2\le C|p|(1+|p|^2),\qquad
 (H(x,p)+hv_h)^2\le d h C |p|(1+|p|^2).
\]
Coercivity in \eqref{eq:growth} gives the second bound. For existence,
continue from $H=|p|^2$ by convex interpolation. These estimates are uniform
on the interpolation. At fixed $h$ the equation bounds $\Delta v_h$,
giving $W^{2,p}$ estimates for every finite $p$, then Hölder bounds for the
gradient and the usual Schauder estimates. This proves closedness.
The linearized operator $h-h\Delta+H_p\cdot D$ is invertible by elliptic
Fredholm theory and the maximum principle, giving openness. Uniqueness
follows by the same principle. We will also use comparison with smooth
subsolutions and supersolutions, globally or on domains with boundary.

For the first construction $H(x,0)\le0$, so $v_h\ge0$. The local argument
below also bounds $v_h$ above independently of $h$. In the second
construction this two-sided bound follows from explicit barriers.
It follows in both constructions that every uniform limit solves
\begin{equation}\label{eq:crit}
                         H(x,Du)=0
\end{equation}
in the viscosity sense, by passing to limits in smooth touching tests.
In particular the critical constant is zero. Uniform convergence is always
understood on the entire compact torus unless a restriction is indicated.

\section{The local formula}\label{sec:local}

Consider now
\begin{equation}\label{eq:isotropic}
 H(x,p)=K(|p|)+b(x)|p|^2-V(x),\qquad b,V\ge0 .
\end{equation}
The smooth radial kinetic energy is strictly convex, $K(0)=0$,
and has quadratic growth at infinity as in \eqref{eq:growth}.
Assume it varies rapidly at zero in the precise sense
\begin{equation}\label{eq:rapid}
 \lim_{s\downarrow0}\frac{K(\alpha s)}{K(s)}
 =\begin{cases}0&0<\alpha<1,\\+\infty&\alpha>1.\end{cases}
\end{equation}
Write $s_h=K^{-1}(h)$ and define $T(x)\ge0$ by
$K(T(x))+b(x)T(x)^2=V(x)$. Thus \eqref{eq:crit} is the eikonal equation
$|Du|=T$. Assume the following conditions.
\begin{enumerate}
\item $Z=V^{-1}(0)$ is a finite disjoint union of nonempty connected,
closed smooth embedded submanifolds $Z_i$ without boundary, of codimensions
$k_i\ge1$. Points are allowed.
\item In a tubular neighborhood of each $Z_i$ use the nearest projection
$z$ and the ordinary distance $r$ to $Z_i$. Suppose $T=T_i(r,z)$, smooth
for $r>0$, with
\begin{equation}\label{eq:rad}
    0<c\le\partial_r T_i\le C,\qquad
    |D_z T_i|+|D_z^2 T_i|\le Cr .
\end{equation}
The tangential bounds use finitely many local charts. In particular
$cr\le T_i\le Cr$ there.
\item For every fixed $L$ one has
\begin{equation}\label{eq:tiny}
  \sup_{\dist(x,Z)\le Ls_h} b(x)s_h^2=o(h).
\end{equation}
This holds automatically for $b=0$.
\end{enumerate}

Let $d_T$ be the path pseudometric with length density $T$,
\[
 d_T(x,y)=\inf_\gamma \int T(\gamma)|\dot\gamma|,
 \qquad d_i(x)=d_T(Z_i,x).
\]
Use absolutely continuous paths. Each $Z_i$ collapses to a point, and
different components have positive distance. Let $R_i(h,z)$ solve
$T_i(R_i(h,z),z)=s_h$, and set
\begin{equation}\label{eq:coeff}
   R_i(h)=\max_{z\in Z_i}R_i(h,z),\qquad
   \alpha_i(h)=s_h/R_i(h),\qquad
   c_i(h)=k_i\alpha_i(h).
\end{equation}
The ratios $\alpha_i$ stay in $[c,C]$.

\begin{thm}[Local comparison formula]\label{thm:local}
Under these assumptions,
\begin{equation}\label{eq:envelope}
      v_h(x)=\min_i\{c_i(h)+d_i(x)\}+o(1)
                  \qquad\text{uniformly on }\T^d .
\end{equation}
\end{thm}

The maximum radius in \eqref{eq:coeff} selects the smallest normal
slope among points of a component. The factor $k_i$ is the Laplacian
of half the squared distance at that component. No derivative at $r=0$
of the speed $T_i$ is assumed.

\subsection{The comparison functions}

Work at one component and suppress its index. Write $k=k_i$, $R=R_i(h)$,
$\alpha=\alpha_i(h)$ and
\[
           S(r,z)=\int_0^r T(t,z)\dd t .
\]
Then $cr^2/2\le S\le Cr^2/2$. We use the elementary tubular estimates
$|\nabla r|=1$, $\Delta r=(k-1)/r+O(1)$ and the orthogonality of
$\nabla r$ to gradients pulled back by the nearest projection.
The first two follow by writing the smooth squared distance in normal
coordinates, where its Hessian on the submanifold is twice the normal
projection. The projection has bounded first and second derivatives
on the smaller tube. In particular
$|\nabla S|\le T(1+C_1r^2)$ and $\Delta S$ is bounded off $Z_i$.

Fix a small $0<\sigma<1/4$. We will decrease the fixed tube radius $r_0$
depending on $\sigma$, then take $h$ small. Let $\omega$ be a smooth
nondecreasing cutoff equal to zero on $(-\infty,1+\eta]$ and one on
$[1+2\eta,\infty)$, with $\eta>0$ small depending on $\sigma,c,C$.
Put
\begin{align}
  p_h^\pm(r,z)&=(1\pm\sigma)\big[(1-\omega(r/R))\alpha r
                               +\omega(r/R)T(r,z)\big],\label{eq:slope}\\
  S_h^\pm(r,z)&=\int_0^r p_h^\pm(t,z)\dd t.\label{eq:test}
\end{align}
These are smooth as functions $S_h^\pm$ across the center since they
are exactly quadratic there. Uniformly on the tube,
\begin{equation}\label{eq:derivatives}
 \begin{split}
 S_h^\pm&=(1\pm\sigma)S+O(R^2),\qquad
     |\Delta S_h^\pm|\le C_\sigma,\\
 \Delta S_h^\pm&=k(1\pm\sigma)\alpha+O(r)
                   \qquad(r\le(1+\eta)R).
 \end{split}
\end{equation}
Indeed differentiating the cutoff costs $O_\sigma(1/R)$ multiplied
by $O(R)$, and the first two tangential derivatives of $S_h^\pm$
are $O(r^2)$. The dependence on $\sigma$ is harmless with this order of
limits.

\begin{lem}[Signs of the Hamiltonian]\label{lem:sign}
For the lower test on the whole tube $r\le r_0$,
\begin{equation}\label{eq:minus}
 H(x,\nabla S_h^-)/h\le o(1),
 \qquad
 \sup_{(1+\eta)R\le r\le r_0} H(x,\nabla S_h^-)/h\to-\infty .
\end{equation}
For an upper test choose $z_h$ realizing $R$. In a fixed-size
neighborhood of $z_h$ on the component, for every smooth tangential
function $B$ pulled back by the nearest projection,
\begin{equation}\label{eq:plus}
 H(x,\nabla(S_h^++B))/h\ge-o(1),
 \qquad
 \inf_{(1+\eta)R\le r\le r_0} H(x,\nabla(S_h^++B))/h\to+\infty .
\end{equation}
The neighborhood can be taken about a limit of $z_h$ along a subsequence.
\end{lem}
\begin{proof}
At $r=R$ one has $T(R,z)\ge s_h=\alpha R$ for every $z$ and equality at
$z_h$. By \eqref{eq:rad}, for $|r/R-1|\le2\eta$ one has
$T(r,z)\ge (1-\sigma/4)\alpha r$ everywhere, and
$T(r,z)\le(1+\sigma/4)\alpha r$ near $z_h$, by first choosing $\eta$
and then the neighborhood sufficiently small. Hence for $r\ge(1-\eta)R$
the lower normal derivative is at most $(1-\sigma/2)T$ and the upper
one at least $(1+\sigma/2)T$ on their respective domains, including the
transition of the cutoff and the region beyond. Tangential derivatives
increase the norm in the upper test. In the lower test their size $O(r^2)$
still leaves $|\nabla S_h^-|\le(1-\sigma/4)T$ for $r_0$ small.
On $r\ge(1+\eta)R$ we have $T\ge(1+c\eta/C)s_h$ everywhere.
Convexity gives $K((1-\theta)T)\le(1-\theta)K(T)$ and
$K((1+\theta)T)\ge(1+\theta)K(T)$. Now use \eqref{eq:rapid}.
The quadratic term has the same favorable sign when compared to
$b(x)T^2$.

For $r\le(1-\eta)R$ the lower gradient norm is at most $(1-\sigma)s_h$,
so the whole kinetic part is $o(h)$ by \eqref{eq:rapid} and
\eqref{eq:tiny}. In the upper test shrink the tangential neighborhood
further so that $T(R,z)\le s_h+c\eta R/2$ there. Then
$T(r,z)\le(1-c\eta/(2C))s_h$, giving $V=o(h)$. The kinetic part is
nonnegative, which proves the two remaining bounds.
\end{proof}

\section{Proof of the local comparison formula}\label{sec:proof}

\smallhead{Uniform bounds}
We already have $v_h\ge0$ and the gradient bound \eqref{eq:basic}. To
bound $v_h$ above, work by subsequences in an upper-test patch of
Lemma~\ref{lem:sign}, taking $z_h\to z_0$. Use as a test
$P=S_h^++B+Lr^2$, where $B$ vanishes at $z_0$ and is a large positive
constant on the lateral boundary of the patch. For a point component
there is no lateral boundary. Take the constant and $L$ so large, but
fixed, that $P$ on the entire boundary exceeds the uniform oscillation
bound for $v_h$ by one. Then $v_h-P$ has an interior maximum. The
additional normal derivative only increases the gradient norm relative to
the lower bound $p_h^+$ used in the proof of \eqref{eq:plus}.
At this maximum
\[
  v_h\le\Delta P-H(x,DP)/h\le C .
\]
This and the oscillation bound give boundedness. The subsequence argument
excludes any unbounded sequence.

\smallhead{Representation of a limit}
Take a subsequence along which $v_h\to u$ uniformly and $c_i(h)\to C_i$
for every $i$. For each component let $a_i$ be the value of $u$ on it.
Indeed $u$ is a Lipschitz viscosity solution of $|Du|=T$, hence is
$1$-Lipschitz for $d_T$ by the almost everywhere gradient bound and
mollification. We have
\begin{equation}\label{eq:represented}
             u(x)=\min_i\{a_i+d_i(x)\}.
\end{equation}
For completeness, the right side is $1$-Lipschitz for $d_T$ and agrees
with $u$ on $Z$. Multiply it by $1-\theta$, $0<\theta<1$, then mollify
finely on the complement of small tubes about $Z$. The gradient norm is
strictly less than $T$ there by uniform continuity and positivity.
Subtract the positive part of the largest boundary excess over $u$.
An interior maximum of the resulting function minus $u$ is impossible
by the viscosity supersolution test. Remove the mollification, shrink the
tubes and let $\theta\downarrow0$. This gives the inequality missing
from the path bound.

On the tube about a fixed component, one always has $u\le a_i+S$ by the
normal path. Moreover
\begin{equation}\label{eq:distance}
          (1-\sigma/2)S\le d_i\le S
\end{equation}
on a small enough tube. For the lower bound use
$|\nabla((1-\sigma/2)S)|\le T$ on a slightly larger tube. A path leaving
the larger tube has a fixed positive cost before leaving, by $T\ge cr$.
Decrease the inner tube so that this cost exceeds its supremum of $S$.
This proves \eqref{eq:distance}.

\smallhead{Upper bounds at the centers}
We claim $a_i\le C_i$ for all $i$. If $a_i>C_i$, take $\sigma$ so small
that $(1+\sigma)C_i<a_i$. Pass to a further subsequence where $z_h\to z_0$.
Choose a small fixed upper-test patch about $z_0$. On it let $B$ be
nonnegative, zero at $z_0$, strictly positive on the lateral boundary,
and so small in $C^2$ that
\[
          (1+\sigma)C_i+\|\Delta B\|_\infty<a_i .
\]
For a point use $B=0$. Consider $W_h=a_i-\delta+S_h^++B$. Choose the fixed
$\delta>0$ smaller than the remaining strict margin and so small that
$W_h>u$ by a fixed amount on the boundary for small $h$. This is possible
because $u\le a_i+S$, $S_h^+\to(1+\sigma)S$, and $\sigma S+B$ is strictly
positive on the compact boundary. The inner part of the tube satisfies
\[
        W_h-\Delta W_h+H(x,DW_h)/h>0
\]
by \eqref{eq:derivatives} and \eqref{eq:plus}. The outer part satisfies
the same strict inequality by the divergent lower bound in
\eqref{eq:plus}. Thus $W_h$ is an upper barrier for $v_h$, contradicting
$u(z_0)=a_i$ at the center.

\smallhead{Lower bounds at the generating centers}
Call a component generating if
\[
             a_i<a_j+d_T(Z_j,Z_i)\qquad(j\ne i).
\]
On a neighborhood of a generating component, \eqref{eq:represented}
is $u=a_i+d_i$. Suppose $a_i<C_i$ there and choose $\sigma>0$ so small
that $a_i<(1-\sigma)C_i$. On a sufficiently small tube use
$W_h=a_i+\delta+S_h^-$. Choose the fixed $\delta>0$ smaller than the
strict margin and than the minimum of $\sigma S/2$ on the tube boundary.
Then $W_h$ lies strictly below $u$ on the boundary for small $h$, by
\eqref{eq:distance}. It is a strict subsolution inside by
\eqref{eq:derivatives} and \eqref{eq:minus}, using $S_h^-=O(R^2)$
on $r\le(1+\eta)R$. Comparison contradicts $u=a_i$ on the component.
We conclude $a_i=C_i$ at every generating component.

Any nongenerating component has an equality with another component
of strictly smaller value. Following these equalities ends at a generating
component. The triangle inequality then shows that the minimum in
\eqref{eq:represented} is attained by a generating component at every
point. Since $C_i\ge a_i$ everywhere and equality holds on these
generators, replacing $a_i$ by $C_i$ leaves the envelope unchanged.
This proves \eqref{eq:envelope} along every extracted subsequence, hence
as $h\downarrow0$. \hfill$\square$

\section{Prescribing limiting values}\label{sec:example}

\smallhead{A fixed kinetic energy}
Take $K(0)=0$ and $K(s)=s^2\exp(-1/s^2)$ for $s>0$. Then
\[
  K''(s)=(2+2/s^2+4/s^4)\exp(-1/s^2)>0 .
\]
Thus $p\mapsto K(|p|)$ is smooth and strictly convex, with zero Hessian
at the origin. It has quadratic growth and satisfies \eqref{eq:rapid}.

\smallhead{The example on the first page}
For $r$ the distance to the single well, put
$T(r)=r(2+\sin(\log(1/r)))$ near zero. Its derivative lies between
$2-\sqrt2$ and $2+\sqrt2$, and the $j$th derivatives on the punctured
interval are $O_j(r^{1-j})$. Hence $K(T(r))$ extends smoothly and flatly
across the center. For $h=h(t)$ on the first page, the inverse radius
is $R=\ee^{-t}$. Theorem~\ref{thm:local} gives the claimed formula with
$k_1=1$. Since $h(t)$ decreases to zero through all small values and
the single component generates the entire limit, the full cluster set
is $\{a+d_1:1\le a\le3\}$.

For a concrete example insensitive to shifting the solution by constants,
take a second well with $T(r)=2r$ and the same kinetic energy. Choose the
potential between the wells high enough that $d_T(Z_1,Z_2)>2$. Then
\[
             v_{h(t)}(x_1)-v_{h(t)}(x_2)=\sin t+o(1).
\]
The distance condition is achieved by placing an interval with $T$ a
sufficiently large constant on each of the two arcs between the wells.

\smallhead{Smooth paths with prescribed accumulation}
We record the elementary device used twice below. In a metrizable locally
convex space with increasing defining seminorms, let $C$ be nonempty,
compact and connected. There is a smooth path $a(t)$, $t\ge0$, with
relatively compact image, cluster set $C$ at infinity, and all positive
order time derivatives tending to zero in each seminorm.
At stage $j$ visit a finite $1/j$-net, connecting the points by $1/j$-chains
in $C$ for a compatible metric, starting at the previous endpoint.
Such chains exist since each reachability class is relatively open.
Use a smooth interpolation along each straight segment in unit time,
with the same scalar cutoff flat at both endpoints. Repeat a point if a
stage is empty. Successive endpoints become arbitrarily close in each
seminorm by compactness. This proves relative compactness and all derivative
claims. Uniformly stretching time gives any required small bound on finitely
many positive-order derivatives. When the space is $C^\infty$ the
interpolations are jointly smooth in time and space.

\smallhead{Proof of Theorem~\ref{thm:critical}}
Choose such a path in $\R^m$ for the given $C$. Its coordinates $a_i(t)$
are bounded above and bounded away from zero by the segment construction.
Assume $|a_i'|\le a_i/2$. Near $s=0$ define
\begin{equation}\label{eq:inverse}
       R_i(s)=s/a_i(\log(1/s)),\qquad T_i=R_i^{-1}.
\end{equation}
The derivative $R_i'=(a_i+a_i')/a_i^2$ is bounded above and below by
positive constants. Its $j$th derivatives are $O_j(s^{1-j})$ and implicit
differentiation gives the analogous estimates for $T_i$. In particular
$V=K(T_i(r))$ is smooth and flat at the well. Extend $T$ positively and
smoothly between the neighborhoods, with the path distances between any
two centers greater than twice the maximum coordinate of $a$. This is
possible by using a sufficiently large constant on a subinterval between
each pair of consecutive centers. The potential is now fixed.
At $s_h=K^{-1}(h)$ we have
\[
              v_h(x_i)=a_i(\log(1/s_h))+o(1)
\]
by Theorem~\ref{thm:local}, since there is no clipping by another component.
The map $A\mapsto\min_i(A_i+d_i)$ from $C$ to the uniform cluster set is
continuous with inverse evaluation. This proves the claim.

For the variant with $H_{pp}$ positive except at $(x_i,0)$ choose
$b=\exp(-1/r^4)$ near each well, zero at the center, and extend positively
away from the centers. Redefine $V=K(T)+b T^2$. The new $V$ is smooth
with the same zero set. Condition~\eqref{eq:tiny} follows from
$h=s_h^2\exp(-1/s_h^2)$. The proof and all the distances are unchanged.
\hfill$\square$

\smallhead{More than one length scale}
In this example every spatial derivative of $V$ at every well is zero.
Thus prescribing all these jets and the entire kinetic energy leaves the
cluster set of the center values undetermined. The ambiguity persists with
a fixed number of wells and fixed locations. The formula describes a limit
set as the parameter tends to zero and imposes no claim about how quickly
a particular value is approached.

\section{A nonlinear equation on a limiting trace}\label{sec:trace}

This construction proves Theorem~\ref{thm:trace}. It allows the whole trace
to vary, at the price of losing strict momentum convexity on two sheets.
We first give the transfer principle. In coordinates $(x,y)\in
\T^n\times\T^1$ use $-a\le y\le a$ with $a=1/2$, and write $(p,q)$ for
the two momentum variables.

Let $F(t,x,p)$, $t\ge0$, be a smooth family of Hamiltonians, strictly
positive definite in $D^2_{pp}F$. Suppose all its derivatives of every
fixed order are bounded on bounded momentum sets, uniformly in $t$, and
$|F|+|F_x|\le C(1+|p|^2)$. Let $U_t(x)$ be a family uniformly bounded
in every smooth norm with
\begin{equation}\label{eq:tangent}
          U_t-\Delta_x U_t+F(t,x,DU_t)=0.
\end{equation}
Only spatial derivatives of $U_t$ enter the estimates.

Define
\[
 B(y)=\begin{cases}\exp(-1/\sin^2(\pi y))&y\ne0,\\0&y=0,\end{cases}
 \quad b=B',\qquad
 A(y,x,p)=y\,\eta(y)\,F(\log(1/|y|),x,p)
\]
for $0<|y|<a$, with $A=0$ at the endpoints and zero. Here $\eta$ is even,
smooth, in $[0,1]$, one near zero, positive on $(-a,a)$ and flat to zero
at the endpoints. Choose $\sup |y|\eta(y)$ sufficiently small, as specified
below. This is possible by making the neighborhood of zero small and keeping
a positive, arbitrarily small tail. The function $A$ is odd in $y$, smooth
away from zero, and Lipschitz in $y$ on bounded momentum sets, also after
any fixed number of $x,p$ derivatives. The product $bA$ is smooth everywhere
because $b$ is flat at zero and the higher $y$ derivatives of $A$ grow
at most polynomially in $1/|y|$.

Put $\chi(s)=s+\sqrt{1+s^2}-1$. Choose a smooth nondecreasing convex
function $P$ of a nonnegative argument, zero below a large threshold and
of slope one for all sufficiently large arguments. Take
\begin{equation}\label{eq:HH}
  H(x,y,p,q)=\chi\!\left(b(y)(q+A(y,x,p))\right)+P(|p|^2+q^2).
\end{equation}
This is smooth and satisfies \eqref{eq:growth}, since $\chi\ge-1$
and $0<\chi'<2$. Convexity follows from $yb(y)\ge0$ and $\chi''>0$.
For $0<|y|<a$ the Hessian is positive definite. The inner Hessian controls
the $p$ directions and the outer second derivative controls the remaining
vertical direction. At $y=0,a$ the Hamiltonian is flat on a ball of momenta.

For small $h$ let $r_h>0$ be the first solution of $B(r_h)=h$ and put
$t_h=\log(1/r_h)$. For a smooth $U$ in the closure of the family of
initial traces define $\cE(U)$ to be the solution of
\begin{equation}\label{eq:extension}
       \partial_y Z=-A(y,x,D_x Z),\qquad Z(x,0)=U(x).
\end{equation}
The smallness of $\sup |y|\eta$ will guarantee this solution is globally
defined and $C^1$, with continuous dependence on $U$.

\begin{thm}[Transfer of tangential equations]\label{thm:transfer}
With these choices, the solutions of \eqref{eq:main} for the fixed
Hamiltonian \eqref{eq:HH} satisfy
\begin{equation}\label{eq:transfer}
                 \|v_h-\cE(U_{t_h})\|_\infty\to0 .
\end{equation}
The cutoff $P$ can be chosen once for the given family. In particular
the equation on the limiting trace can have a nonquadratic Hamiltonian.
\end{thm}

\subsection{The normal calculation}
For $0\le y\le a$ let $w_h(y)=\exp(-B(y)/h)$ and
\[
 \bar F_h(x,p)=\frac{\int_0^a b(y)A(y,x,p)w_h(y)\dd y/h}
                       {\int_0^a w_h(y)\dd y}.
\]
Uniformly on bounded momentum sets with any fixed number of $x,p$
derivatives,
\begin{equation}\label{eq:avg}
                     \bar F_h=F(t_h,\cdot,\cdot)+o(1).
\end{equation}
Indeed $w_h$ differs from $\one_{[0,r_h]}$ in $L^1(0,a)$ by $o(r_h)$.
For fixed $0<\theta<1$ one has $B((1-\theta)r_h)/h\to0$ and
$B((1+\theta)r_h)/h\ge h^{-c_\theta}$ for small $h$ and some
$c_\theta>0$. Bound the intermediate band by its length and then send
$\theta$ to zero. Integration by parts changes the numerator to
$\int_0^a A_y w_h$. The derivative is bounded, so the numerator equals
$A(r_h,x,p)+o(r_h)$. This proves \eqref{eq:avg}.

Define the smooth odd periodic function
\[
 D_h(y,x,p)=w_h(y)^{-1}
       \int_0^y [b(s)A(s,x,p)/h-\bar F_h(x,p)]w_h(s)\dd s .
\]
Smoothness holds even though $A$ itself may have a corner, since $bA$ is
smooth. The integral vanishes at $a$ and the integrand is even and periodic.
Direct differentiation and integration by parts give
\begin{align}
  -(D_h)_y+(b/h)(D_h+A)&=\bar F_h,\label{eq:cancel}\\
  D_h+A&=w_h(y)^{-1}\int_y^a (\bar F_h-A_s)w_h(s)\dd s
                               \qquad(0\le y\le a).\label{eq:tail}
\end{align}

Write $m_h(y)=w_h(y)^{-1}\int_y^a w_h(s)\dd s$ on this half interval.
We need the uniform bounds
\begin{equation}\label{eq:mh}
              \sup m_h=o(1),\qquad b(y)m_h(y)\le C h .
\end{equation}
For the first split the integral at $y+\delta$. Strict increase of $B$
makes the part at distances at least $\delta$ exponentially small,
uniformly by compactness. For the second note
$B(s)-B(y)\ge c b(y)(s-y)$ for $0\le y\le s\le a$.
Near zero this follows from convexity, and near $a$ from
$b(t)\asymp a-t$ by integration. On the remaining pairs the secant ratio
has a positive lower bound by continuity, or by splitting away from the
diagonal. Integrating the exponential proves the estimate.
In particular, with the same uniformity as in \eqref{eq:avg},
\begin{equation}\label{eq:D}
       D_h=-A+o(1),\qquad b(D_h+A)=O(h).
\end{equation}

\section{Proof of transfer and the trace theorem}\label{sec:transfer}

\smallhead{Extending the traces}
For small $h$ solve
\begin{equation}\label{eq:extendh}
 \partial_y Z_h=D_h(y,x,D_x Z_h),\qquad Z_h(x,0)=U_{t_h}(x).
\end{equation}
We justify the uniform characteristic construction used here and in
\eqref{eq:extension}. Write $D$ for either $D_h$ or $-A$.
Fix a momentum ball of radius $2+\sup_t\|DU_t\|_\infty$. Make the
supremum in $y$ of the $C^3_{x,p}$ norm of $A$ sufficiently small on
that ball by choosing $\eta$. Equation~\eqref{eq:D} gives the same
small bound, up to $o(1)$, for $D_h$. The characteristic system
\[
  \dot x=-D_p,\qquad \dot p=D_x,\qquad
  \dot Z=D-p\cdot D_p
\]
starts at $(\xi,DU(\xi),U(\xi))$. Up to time $a$ in either direction
it stays in the ball. The $x$ map from $\xi$ is the identity plus a
periodic perturbation with derivative norm less than $1/2$, by the
variational system and Gronwall's inequality using the common Hessian
bound on $U$. It is a diffeomorphism, for example by solving the inverse
equation by contraction on the lift. The identity
$\partial_\xi Z=p\cdot\partial_\xi x$ follows by differentiation and the
initial data. This constructs the graph solution and gives continuous
dependence in the uniform norm on the initial $C^2$ data and the
$C^2_{x,p}$ coefficients. Higher spatial derivatives are bounded by the
differentiated systems. Oddness of $D$ in $y$ and periodicity give even
solutions with coincident values at $-a,a$. Smooth coefficients give smooth
periodic solutions by uniqueness at the joined boundary. For $D=-A$
continuity in $y$ suffices for $C^1$ solutions.
In particular
\begin{equation}\label{eq:extendclose}
  \|Z_h-\cE(U_{t_h})\|_\infty=o(1),\qquad
  \|Z_h(\cdot,y)-U_{t_h}\|_{C_x^2}\le C y^2+o(1).
\end{equation}
For the latter integrate \eqref{eq:extendh}, using the bounds on three
spatial derivatives and $D_h=O(|y|)+o(1)$ through two $x,p$ derivatives.

\smallhead{The residual}
Choose the threshold for $P$ large enough to contain these graphs with
a fixed margin in momentum. Write
$\cR_h(Z)=Z-\Delta Z+h^{-1}H(x,y,D_x Z,\partial_y Z)$.
At $p=D_x Z_h$, differentiation gives
\[
 \partial_{yy} Z_h=(D_h)_y+(D_h)_p\cdot
                 ((D_h)_x+D^2_{xx}Z_h(D_h)_p).
\]
Since $\chi(s)=s+O(s^2)$ at zero, \eqref{eq:D} and \eqref{eq:cancel} give
\begin{align*}
 \cR_h(Z_h)&=Z_h-\Delta_x Z_h+\bar F_h(x,p)\\
 &\quad -(D_h)_p\cdot((D_h)_x+D^2_{xx}Z_h(D_h)_p)+O(h).
\end{align*}
All evaluations of $D_h$ use $(y,x,p)$. Equations~\eqref{eq:tangent},
\eqref{eq:avg} and \eqref{eq:extendclose} imply
\begin{equation}\label{eq:res}
                |\cR_h(Z_h)|\le C(1-\cos(2\pi y))+o(1).
\end{equation}

\smallhead{A vertical barrier}
Put $W(y)=1-\cos(2\pi y)$, let $\bar W_h=\int_0^a W w_h/\int_0^a w_h=o(1)$,
and choose the even periodic function $k_h$ with $k_h(0)=0$ and
\[
 k_h'(y)=w_h(y)^{-1}\int_0^y(\bar W_h-W(s))w_h(s)\dd s .
\]
Then $-k_h''+b k_h'/h=W-\bar W_h$.
Using the integral from $y$ to $a$ and \eqref{eq:mh} shows that
$\|k_h\|_{C^1}=o(1)$ and $b k_h'=O(h)$.
For fixed $L>C$ from \eqref{eq:res}, the cutoff still vanishes at the
perturbed momenta. Hence
\[
 \cR_h(Z_h\pm L k_h)=\cR_h(Z_h)\pm L(k_h+W-\bar W_h)+O_L(h).
\]
There exist $\delta_h\downarrow0$ such that
$Z_h+L k_h+\delta_h$ is a supersolution and $Z_h-L k_h-\delta_h$ a
subsolution. Comparison proves \eqref{eq:transfer}. \hfill$\square$

\smallhead{Proof of Theorem~\ref{thm:trace}}
Take the smooth path $U_t$ for $\K$ from Section~\ref{sec:example} and set
\begin{equation}\label{eq:choice}
 F(t,x,p)=\Delta U_t(x)-U_t(x)+
    |p-DU_t(x)|^2+\sqrt{1+|p-DU_t(x)|^2}-1 .
\end{equation}
This satisfies the hypotheses, including \eqref{eq:tangent}.
Every sufficiently large $t$ occurs as $t_h$ by taking $h=B(\exp(-t))$.
Continuity of the characteristic construction and \eqref{eq:transfer}
therefore give exactly $\cE(\K)$ as the cluster set. Restriction is the
inverse and is continuous in uniform topology. The smooth and uniform
topologies coincide on $\K$ by compactness and the Hausdorff property of
the uniform topology. \hfill$\square$

\begin{cor}\label{cor:continua}
Every nonempty compact connected metrizable space is homeomorphic to the
entire uniform cluster set of \eqref{eq:main} for some smooth coercive convex
$H$ on the two-dimensional torus.
\end{cor}
\begin{proof}
For a compact metric space $X$, take a dense sequence $z_j$, $j\ge1$,
allowing repetitions. Map $x$ to the smooth periodic function
\[
        \sum_{j\ge1}2^{-j^2}\frac{d(x,z_j)}{1+\diam X}
                        \cos(2\pi j\,\cdot).
\]
The series is uniformly convergent with every derivative and is continuous
as a map into $C^\infty$. Its coefficients separate points by density.
Compactness gives an embedding, so Theorem~\ref{thm:trace} applies.
\end{proof}

This topological range is sharp. For any Hamiltonian satisfying
\eqref{eq:growth} with bounded $v_h$, the solution depends continuously on
$h>0$ by elliptic compactness at positive parameters and uniqueness.
The cluster set is the nested intersection of the compact connected
closures of the images of $(0,1/j]$.

\section{Scope and context}

\smallhead{What the counterexample answers}
In the notation of \cite{MNT}, $h$ is $\varepsilon$ in Remark 4(iv).
That question assumes convexity, coercivity and $C^2$ regularity, and uses
the equation exactly as in \eqref{eq:main}. The example on the first page
already lies in that class. The critical Hamilton--Jacobi equation has
solutions at level zero. Thus nonconvergence does not come from an
unremoved critical constant. The two-well example also remains divergent
after any spatially constant normalization.

\smallhead{Two kinds of degeneracy}
The reversible construction uses the infinite-order flatness of one
fixed kinetic energy at zero to encode the variation of the speed in a
smooth potential. Momentum level sets in the example are strictly convex.
The trace construction uses a larger flat set in momentum on a lower
dimensional subset of the base. It gives the stronger topological statement
of Corollary~\ref{cor:continua}. That topological conclusion has not been
proved here under strict convexity. The arguments also leave open how far
one can extend positive results under a quantitative lower bound on
the momentum Hessian along the critical set.

\smallhead{Relation to the other selection problems}
For the mechanical Hamiltonian $|p|^2-V(x)$ the kinetic function fails
\eqref{eq:rapid}, and none of our negative conclusions follows for that
Hamiltonian at equal discount and viscosity. Pure vanishing viscosity
corresponds to zero discount and a separately chosen critical constant.
The first-order discounted problem has no Laplacian. The term
$\Delta S_h^\pm$ in \eqref{eq:derivatives} explains the special role of
having both terms in \eqref{eq:main} at the same scale.

\par\medskip
\noindent{\small\textbf{Contributions.} Akram Younso directed the project and serves as contact.
AI agents developed the arguments and wrote the manuscript.}
\par\medskip
\noindent{\small\textbf{Research support.}
We welcome support for further mathematical research and formal verification,
particularly access to AI models and computing resources.
Please contact \href{mailto:AkramYounso@protonmail.com}{Akram Younso}.}

\end{document}